\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,needspace}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{hyperref}
\definecolor{links}{HTML}{0057B8}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,pdftitle={Generalized resolvents near compact subsets of the Saphar resolvent set},pdfauthor={Yaashaa Golovanov},pdfsubject={Revision 2026-12-24d}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ran}{\operatorname{Ran}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle in Honor of\par
  Vladimir Arnold and Jerrold Marsden\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\title[Generalized resolvents near compact subsets]{Generalized resolvents near compact subsets of the Saphar resolvent set}
\author{Yaashaa Golovanov}
\date{24 December 2026}
\begin{document}
\begin{abstract}
We give a negative answer to the compact-subset question in M\"uller's Remark C.13.2. We construct an invertible bounded operator $T$ on a complex Banach space with an annular component of its Saphar resolvent set. Throughout that annulus, $T-\lambda I$ is left invertible, but on no concentric circle in the annulus does there exist a family of generalized inverses satisfying the resolvent identity. The obstruction is the nonzero Fredholm index of the upper-left block of the monodromy operator. We also prove that for any bounded operator on a complex Banach space, every compact subset of a simply connected domain in its Saphar resolvent set admits a generalized resolvent on a neighborhood. The proof uses two finite polynomial substitutions to fix complements of the ranges and kernels of the pencil.
\end{abstract}
\maketitle

\section{The compact-subset question}\label{sec:question}
Suppose we want to solve $Ax=y$ for a bounded operator $A$ on a nonzero complex Banach space $X$. The datum $y$ may lie outside the range, and any two solutions differ by a vector in the kernel. Suppose we can choose closed subspaces $M,N$ giving topological direct sums
\[
 X=\ran A\dotplus M=\ker A\dotplus N.
\]
For $y=a+m$ with $a\in\ran A$, $m\in M$, discard $m$ and take the unique solution in $N$ of $Ax=a$. This defines a bounded operator $Ry=(A|_N)^{-1}a$, since $A|_N:N\to\ran A$ is a bounded bijection between Banach spaces. Thus $AR$ projects onto $\ran A$ along $M$, and $RA$ onto $N$ along $\ker A$.

It follows that $ARA=A$ and $RAR=R$. We call any $R\in\B(X)$ satisfying these equations a \emph{generalized inverse} of $A$. The equations recover the two decompositions. Indeed, $AR$ fixes $\ran A$ and has kernel $\ker R$ since $R(AR)=R$. Likewise $RA$ fixes $\ran R$ and has kernel $\ker A$ since $A(RA)=A$. Thus $M=\ker R$ and $N=\ran R$.

Now fix $T\in\B(X)$ and put $A_\lambda=T-\lambda I$. Can we make these choices simultaneously for many $\lambda$? Even holomorphic dependence of the inverse requires care. For $T=0$ on $\C$, each $A_\lambda$ has a generalized inverse. It is zero at $\lambda=0$ and necessarily $-1/\lambda$ elsewhere, so there is a pole at zero.

What would a holomorphic choice $R_\lambda$ near zero imply? For $x\in\ker T$, the vector $x(\lambda)=(I-R_\lambda A_\lambda)x$ lies in $\ker A_\lambda$ and $x(0)=x$. Writing $x(\lambda)=\sum_{j\ge0}\lambda^j x_j$ in $Tx(\lambda)=\lambda x(\lambda)$ gives $Tx_j=x_{j-1}$ for $j\ge1$. Hence $x=T^jx_j$ for every $j\ge1$ \cite[proof of Theorem~13.9, p.~133]{Muller}. This is precisely what fails at zero in the scalar example.

An operator $A$ is \emph{Saphar} if it has a generalized inverse and $\ker A\subset\bigcap_{j\ge1}\ran A^j$ \cite[Definition~13.3 and the following equivalence, pp.~130--131]{Muller}. Write $\rho_{\mathrm{Sap}}(T)=\{\lambda:A_\lambda\text{ is Saphar}\}$ and $\sigma_{\mathrm{Sap}}(T)=\C\setminus\rho_{\mathrm{Sap}}(T)$. M\"uller's Theorem~13.10 \cite[pp.~133--134]{Muller}, attributed to Shubin in C.13.3, supplies a holomorphic family of generalized inverses on this entire open set.

\Needspace{7\baselineskip}
Can we also keep $M$ and $N$ fixed? A \emph{generalized resolvent} on an open set $V$ is a norm-holomorphic family $G_\lambda$ of generalized inverses of $A_\lambda$ satisfying
\begin{equation}\label{eq:res}
 G_\lambda-G_\mu=(\lambda-\mu)G_\lambda G_\mu
\end{equation}
for $\lambda,\mu$ in the same component of $V$. M\"uller writes the identity for all pairs. Both conventions give the same conclusions here, since we construct a connected neighborhood and any circle lies in one component of its neighborhood.

M\"uller \cite[Remark C.13.2, p.~147]{Muller} asks for such a family on $\rho_{\mathrm{Sap}}(T)$ or at least near every compact subset. On a complex separable infinite-dimensional Hilbert space the analytic family above puts $\rho_{\mathrm{Sap}}(T)$ in the regularity domain of Badea and Mbekhta \cite[Theorem~2.2, pp.~2951--2952]{BM99}. They obtain a generalized resolvent on each relatively compact open subset of that domain, with $-G_\lambda$ for their pencil $\lambda I-T$.

What does \eqref{eq:res} add? If it holds for all pairs in a set, writing it as
\[
 G_\lambda=(I+(\lambda-\mu)G_\lambda)G_\mu,\qquad
 G_\mu=G_\lambda(I-(\lambda-\mu)G_\mu)
\]
and interchanging the parameters shows that $\ker G_\lambda$ and $\ran G_\lambda$ are fixed. These are precisely the two complements $M,N$ from the opening construction. Conversely, the last calculation of Section~\ref{sub:inverse} deduces \eqref{eq:res} from these fixed complements alone. See also Badea and Mbekhta \cite[Theorem~2.7]{BM97}.

On a circle we shall obstruct even the first choice, $M$, by following the quotient $X/\ran A_\lambda$ once around the circle. On a simply connected domain we shall put the quotients and kernels in fixed coordinates and use them to construct both complements near each prescribed compact set.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:negative}
For any $0<r<1$ there exist an infinite-dimensional complex Banach space $X$ and an invertible $T\in\B(X)$ with
\[
 \sigma(T)=\{\lambda:r\le\abs\lambda\le1\},\qquad
 \rho_{\mathrm{Sap}}(T)=\rho_\ell(T)=\C\setminus\bigl(\{\abs\lambda=r\}\cup\{\abs\lambda=1\}\bigr),
\]
where $\rho_\ell(T)$ denotes the left resolvent set in the sense of left invertibility. Nevertheless, for every $r<s<1$ there is no generalized-inverse family satisfying \eqref{eq:res} for all pairs of points of the compact circle $\{\abs\lambda=s\}$. In particular, no open neighborhood of that circle carries a generalized resolvent.
\end{theorem}

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:positive}
Let $T\in\B(X)$, let $U\subset\rho_{\mathrm{Sap}}(T)$ be a simply connected planar domain, let $K\subset U$ be compact and fix $\lambda_0\in U$. There are a connected open set $V$ with $K\cup\{\lambda_0\}\subset V$ and $\overline V$ compact in $U$, and a generalized resolvent $G$ on $V$. Moreover, there are closed subspaces $M,N\subset X$ such that
\[
 X=\ran A_\lambda\dotplus M=\ker A_\lambda\dotplus N,
 \qquad \ker G_\lambda=M,\quad \ran G_\lambda=N\qquad(\lambda\in V).
\]
The direct sums are topological. No finite-dimensionality assumption is imposed on the kernels or defects.
\end{theorem}

\subsection*{Origins of the investigation and related work}
My earlier paper \cite[Theorem~1.1]{Golovanov} gave an example on a Hilbert space in which no generalized resolvent exists on the whole unit disc, although every compact subset of the disc has a neighborhood carrying one \cite[Theorem~2.2]{BM99}. The compact-subset question on Banach spaces was not settled by that example.

In studying the inverse-radius formula I considered an invertible element $a$ of a unital $C^*$-algebra $\mathcal A$ \cite[Theorems~1.6--1.7, Sections~9--10]{Annulus}. On each circle $|\lambda|=s$, $1<s<2$, the right ideals $(a-\lambda 1)\mathcal A$ have no common closed complementary right ideal. Yet left multiplication by $a$ on $\mathcal A$ admits a left resolvent throughout the annulus. A counterexample with left-invertible translates would have to exclude every common closed linear complement of their ranges.

This is when I chose to take this up with AI (Claude and Astra). It proposed two ways forward. The negative construction uses Douady's disconnected general linear group. Evaluation of holomorphic sections should return after a circuit of the annulus with a change of coordinates that no common complement could realize. The positive construction applies the polynomial lift developed in \cite[Theorem~1.2, Sections~3--4]{Lift} to both defect projections, in opposite multiplication orders. M\"uller's Theorem~13.10 supplies the analytic generalized inverse with which to start the latter argument. The bounded division in the section space and the two fixed-complement calculations are carried out below.

Either proof may be read directly after this section. Section~\ref{sec:annulus} uses elementary Fredholm theory and holomorphic functions on a strip. Section~\ref{sec:positive} uses Banach-valued holomorphy, the Riemann mapping theorem and scalar Runge approximation. For notation, see \hyperref[notation]{page~\pageref*{notation}}.

\section{A quotient that cannot be trivialized around a circle}\label{sec:annulus}
How could a single circuit obstruct a common complement? Fix $r<s<1$ and write $\lambda(t)=se^{it}$, $0\le t\le2\pi$. Suppose a norm-continuous family of bounded linear surjections $B_t:X\to E$ onto a Banach space $E$ satisfies
\[
 \ker B_t=\ran A_{\lambda(t)},\qquad B_{2\pi}=m B_0,\qquad m\in GL(E).
\]
The quotient $X/\ran A_{\lambda(t)}$ is the same at both ends of the path. Its coordinates have changed by $m$, the monodromy. On a common closed complement $F$ of the ranges, each $B_t$ would restrict to an isomorphism onto $E$. Consequently
\[
 t\longmapsto (B_t|_F)(B_0|_F)^{-1}
\]
would join $I_E$ to $m$ in the group $GL(E)$ of bounded invertible operators on $E$. We shall first choose $m$ for which such a path is impossible and then realize $B_t$ by evaluation.

\Needspace{7\baselineskip}
\subsection{Distinguishing components by a block index}\label{sub:twist}
We need a quantity which is constant along paths but takes different values at two invertible operators. Recall that $B\in\B(Y)$ is Fredholm if its range is closed and its kernel and cokernel are finite dimensional. Its index is
\[
 \ind B=\dim\ker B-\dim(Y/\ran B).
\]
The index is locally constant on the Fredholm operators, but it vanishes on every invertible operator. In Douady's example \cite{Douady} one examines a single block instead. What would ensure that the block remains Fredholm along \emph{every} invertible path?

On $E=Y\oplus Z$, write $g=(g_{ij})\in GL(E)$ and $g^{-1}=(h_{ij})$. Multiplying in the two orders gives
\[
 g_{11}h_{11}=I_Y-g_{12}h_{21},\qquad
 h_{11}g_{11}=I_Y-h_{12}g_{21}.
\]
If every bounded map $Z\to Y$ is compact, then $g_{12}$ and $h_{12}$ are compact. Thus $h_{11}$ inverts $g_{11}$ modulo compact operators, which makes $g_{11}$ Fredholm by Atkinson's theorem. Since $g\mapsto g_{11}$ is continuous, $\ind g_{11}$ is constant along each norm-continuous path in $GL(E)$ \cite[Theorems~16.13 and~16.17, pp.~159, 161]{Muller}.

Take $1\le p<q<\infty$ and $E=\ell^p(\mathbb N_0)\oplus_\infty\ell^q(\mathbb N_0)$. Pitt's theorem \cite{Pitt} gives precisely this compactness. To see it, suppose some bounded $D:\ell^q\to\ell^p$ maps a bounded sequence to one with no norm-convergent subsequence. Since $1<q<\infty$, the original sequence in $\ell^q$ has a weakly convergent subsequence by reflexivity. Subtracting its weak limit and passing to a further subsequence gives bounded weakly null $x_j$ with $\norm{Dx_j}_p\ge\epsilon>0$.

Why should the exponents force a contradiction? In $\ell^d$ a sum of $n$ disjointly supported unit vectors has norm $n^{1/d}$. Since $1/p>1/q$, we seek disjoint blocks approximating the vectors \emph{and} disjoint blocks approximating their images.

Both $x_j$ and $Dx_j$ tend to zero coordinatewise. Start with $N_0=-1$. At step $k\ge1$ choose $j_k$ increasing so that the restrictions of $x_{j_k}$ and $Dx_{j_k}$ through $N_{k-1}$ have norms below $\epsilon 2^{-k-2}$. Choose $N_k>N_{k-1}$ so both tails beyond $N_k$ satisfy the same bound. Denote the restrictions to $(N_{k-1},N_k]$ by $v_k,w_k$, extended by zero elsewhere. Then
\[
 \max\{\norm{x_{j_k}-v_k}_q,\norm{Dx_{j_k}-w_k}_p\}
 \le \epsilon 2^{-k-1}.
\]
Thus $\norm{v_k}_q\le C:=\sup_j\norm{x_j}_q$ and $\norm{w_k}_p\ge\epsilon/2$. Why choose summable errors? Replacing any initial sum by its blocks costs at most $\sum_{k\ge1}\epsilon 2^{-k-1}=\epsilon/2$ in either space. Disjoint supports now give
\begin{align*}
 \Big\|\sum_{k=1}^n x_{j_k}\Big\|_q
 &\le \Big(\sum_{k=1}^n\norm{v_k}_q^q\Big)^{1/q}+\epsilon/2
 \le Cn^{1/q}+\epsilon/2,\\
 \Big\|D\sum_{k=1}^n x_{j_k}\Big\|_p
 &\ge \Big(\sum_{k=1}^n\norm{w_k}_p^p\Big)^{1/p}-\epsilon/2
 \ge (\epsilon/2)n^{1/p}-\epsilon/2.
\end{align*}
The second norm cannot exceed $\norm D$ times the first. This contradicts $1/p>1/q$ as $n\to\infty$.

To give the upper-left block a nonzero index, take the forward shift $S_p$, whose range has codimension one. The backward shift $B_q$ on the other summand has a one-dimensional kernel and is onto. We can transfer that otherwise unused first coordinate of the second input into the missing first coordinate of the first output, making the whole operator invertible. Write $S_d,B_d$ for the forward and backward shifts on $\ell^d$ and $P_{de}:\ell^e\to\ell^d$ for the first-coordinate map into the first unit vector, for $d,e\in\{p,q\}$. This gives
\begin{equation}\label{eq:m}
 m=\begin{pmatrix}S_p&P_{pq}\\0&B_q\end{pmatrix},\qquad
 m^{-1}=\begin{pmatrix}B_p&0\\P_{qp}&S_q\end{pmatrix}.
\end{equation}
Indeed, $B_d S_d=I$, $S_dB_d=I-P_{dd}$, $B_dP_{de}=P_{de}S_e=0$, and $P_{de}P_{ed}=P_{dd}$. Multiplying in each order gives $I_E$. The upper-left block of $m$ has index $-1$, whereas that of $I_E$ has index zero. No norm-continuous path in $GL(E)$ can join $I_E$ to $m$.

\subsection{A Banach space of holomorphic sections}\label{sub:sections}
We now have $m$. How can evaluation acquire this change of coordinates? An ordinary function on the annulus returns to its initial value after a circuit, while a logarithm gains $2\pi i$. On the logarithmic strip we can prescribe $f(\zeta+2\pi i)=mf(\zeta)$. Multiplication by $e^\zeta$ preserves this rule and gives our operator $T$.

Fix a lift $e^{\zeta_0}=\lambda$ of a point in the annulus. Every $(e^\zeta-\lambda)g(\zeta)$ vanishes at $\zeta_0$. To identify the quotient with $E$ by evaluation we need to realize every value and divide every section vanishing there by $e^\zeta-\lambda$. If a bounded linear map $J_\lambda$ realizes the values, we can first subtract $J_\lambda f(\zeta_0)$ from an arbitrary $f$. Bounded division of the remainder will then give a left inverse on the whole space. We may make both choices separately at each point. The contradiction will require continuity only of evaluation itself.

Let \phantomsection\label{sym:strip}$\Sigma=\{\zeta:\log r<\operatorname{Re}\zeta<0\}$ and $Q=\{\zeta\in\Sigma:0\le\operatorname{Im}\zeta\le2\pi\}$. Define
\begin{align*}
 X=\bigl\{f:\Sigma\to E:\ & f\text{ is holomorphic},\quad
 f(\zeta+2\pi i)=m f(\zeta),\\
 &\norm f_X:=\sup_{\zeta\in Q}\norm{f(\zeta)}_E<\infty\bigr\},\qquad
 (Tf)(\zeta)=e^\zeta f(\zeta).
\end{align*}
The equivariance implies that a function vanishing on $Q$ vanishes throughout $\Sigma$. For a compact subset of $\Sigma$, only finitely many translates of $Q$ are needed to cover it. On $Q+2\pi ik$, the norm of $f$ is bounded by $\norm{m^k}\norm f_X$. A Cauchy sequence in $X$ therefore converges locally uniformly on $\Sigma$, with a holomorphic equivariant limit. Uniform convergence on $Q$ gives convergence in $X$. This proves completeness. Multiplication by $e^\zeta$ and by $e^{-\zeta}$ preserves equivariance and has norm at most $1$ and $r^{-1}$, respectively. Hence $T$ is bounded and invertible on $X$.

Fix $r<\abs\lambda<1$ and choose $\zeta_0\in Q$ with $e^{\zeta_0}=\lambda$. To interpolate by a bounded linear rule we seek a holomorphic $\B(E)$-valued function $\Phi$, bounded on $Q$, with $\Phi(\zeta+2\pi i)=m\Phi(\zeta)$ and $\Phi(\zeta_0)$ invertible. Try a sum of translates $\psi(\zeta-\zeta_0-2\pi ik)b_k$. Translation by $2\pi i$ replaces the coefficient $b_k$ by $b_{k+1}$ after reindexing. We can therefore arrange the transformation law by taking $b_0=I_E$ and $b_{k+1}=mb_k$, so $b_k=m^k$ for all $k\in\Z$.

What should $\psi$ do? We want its central value to be one and its other translates at $\zeta_0$ to contribute arbitrarily little, even after multiplication by $m^k$. Since $\operatorname{Re}\bigl((x+iy)^2\bigr)=x^2-y^2$ and horizontal displacements in the strip are bounded, $\psi(w)=\exp(cw^2)$ gives Gaussian decay in the direction of translation.

For $c>0$ put
\begin{equation}\label{eq:gaussian}
 \Phi(\zeta)=\sum_{k\in\Z}\exp\bigl(c(\zeta-\zeta_0-2\pi i k)^2\bigr)m^k.
\end{equation}
Write $M_0=\max(1,\norm m,\norm{m^{-1}})$. At $\zeta=x+iy$ the norm of the $k$th term is bounded by
\[
 \exp\bigl(c(\log r)^2-c(y-\operatorname{Im}\zeta_0-2\pi k)^2\bigr)M_0^{\abs k}.
\]
On a set of bounded imaginary parts this has a summable majorant, by the negative quadratic term in $k$. Thus $\Phi$ is norm-holomorphic on $\Sigma$ and bounded on $Q$. Reindexing the absolutely convergent series gives $\Phi(\zeta+2\pi i)=m\Phi(\zeta)$. At $\zeta_0$ the $k=0$ term is the identity, and
\[
 \norm{\Phi(\zeta_0)-I_E}\le\sum_{k\ne0}e^{-4\pi^2ck^2}M_0^{\abs k}\longrightarrow0\qquad(c\to\infty).
\]
For $c\ge1$ the sum is dominated by a fixed convergent series. Choose $c$ with this norm less than one. The Neumann series inverts $\Phi(\zeta_0)$, and the bounded map \phantomsection\label{sym:interpolation}$J_\lambda:E\to X$ defined by
\[
 (J_\lambda v)(\zeta)=\Phi(\zeta)\Phi(\zeta_0)^{-1}v
\]
satisfies $\operatorname{ev}_{\zeta_0}J_\lambda=I_E$, where $\operatorname{ev}_{\zeta_0} f=f(\zeta_0)$. In particular $X$ is infinite dimensional. The projection $J_\lambda\operatorname{ev}_{\zeta_0}$ gives a complement $J_\lambda E$ of the functions vanishing at $\zeta_0$. The complement may depend on the point.

\subsection{Division by the pencil}\label{sub:division}
For $f\in X$ put $h=f-J_\lambda f(\zeta_0)$, so $\norm h_X\le(1+\norm{J_\lambda})\norm f_X$. By equivariance, $h$ vanishes at $\zeta_k=\zeta_0+2\pi ik$ for every $k\in\Z$. These are exactly the simple zeros of $e^\zeta-\lambda$ on $\Sigma$. Define
\begin{equation}\label{eq:leftinverse}
 (L_\lambda f)(\zeta)=\frac{h(\zeta)}{e^\zeta-\lambda},
\end{equation}
with removable singularities filled in. At $\zeta_k$ both numerator and denominator have a factor $\zeta-\zeta_k$, and the remaining scalar factor has value $\lambda\ne0$. Membership in $X$ still requires a uniform bound on $Q$, including near its horizontal seams.

Take $0<b<\pi/2$ small enough that all the closed discs of radius $b$ about $\zeta_k$ lie in $\Sigma$. Only finitely many of them meet $Q$. Their points are in $\Sigma$ with imaginary parts between $-2\pi$ and $4\pi$, on which $\norm{h(\zeta)}\le M_0\norm h_X$ by equivariance. On the boundary of each such disc,
\[
 \abs{e^\zeta-\lambda}=\abs\lambda\abs{e^{\zeta-\zeta_k}-1}
 \ge d_1:=\abs\lambda\min_{\abs w=b}\abs{e^w-1}>0.
\]
The minimum is positive because the only zero of $e^w-1$ in $|w|<2\pi$ is zero. The maximum principle, applied to continuous linear functionals of the holomorphic quotient in \eqref{eq:leftinverse}, bounds its norm on each whole disc by $M_0\norm h_X/d_1$. On the compact rectangle $\{\log r\le\operatorname{Re}\zeta\le0,\ 0\le\operatorname{Im}\zeta\le2\pi\}$ with the open discs removed, the modulus of the denominator has a positive minimum $d_2$. All zeros in the rectangle have been removed, and on the vertical edges $\abs{e^\zeta}$ equals $r$ or $1$. On the remaining points of $Q$ the quotient is therefore bounded by $\norm h_X/d_2$.

The quotient inherits the transformation law by periodicity of the denominator and, at the zeros, by continuity. Thus
\[
 \norm{L_\lambda f}_X\le (1+\norm{J_\lambda})\max\{M_0/d_1,1/d_2\}\norm f_X.
\]
This bound is for the chosen $\lambda$. If $f=A_\lambda g$, then $f(\zeta_0)=0$ and division returns $g$. For arbitrary $f$, multiplication restores $h$. We have proved
\begin{equation}\label{eq:range}
 L_\lambda A_\lambda=I_X,\qquad
 A_\lambda L_\lambda=I_X-J_\lambda\operatorname{ev}_{\zeta_0},\qquad
 \ran A_\lambda=\ker\operatorname{ev}_{\zeta_0}.
\end{equation}
The last equality follows from the second equation and from evaluation of $A_\lambda f$. The evaluation is onto $E\ne\{0\}$, so $A_\lambda$ is not onto. Thus every interior point of the annulus belongs to the ordinary spectrum and to the left-invertibility set. The left inverse is a generalized inverse and $\ker A_\lambda=0$, so $A_\lambda$ is Saphar.
\Needspace{7\baselineskip}
For $\abs\lambda<r$ or $\abs\lambda>1$, multiplication by $(e^\zeta-\lambda)^{-1}$ is bounded and inverts $A_\lambda$. Closedness of the spectrum gives the closed annulus. To see why its boundary circles lie in $\sigma_{\mathrm{Sap}}(T)$ \cite[p.~132]{Muller}, suppose a boundary point were Saphar. The holomorphic generalized inverse $R_\mu$ of Section~\ref{sec:question} would agree with the ordinary inverse at nearby resolvent points $\mu$. Passing to the limit in $A_\mu R_\mu=R_\mu A_\mu=I$ along such points would give invertibility at the boundary. Since left invertibility implies the Saphar property, this proves both spectral descriptions in Theorem~\ref{thm:negative}.

\subsection{The contradiction on a compact circle}\label{sub:path}
Suppose $G_\lambda$ is a generalized-inverse family satisfying \eqref{eq:res} on $C_s=\{\abs\lambda=s\}$, $r<s<1$. Left multiplication of $A_\lambda G_\lambda A_\lambda=A_\lambda$ by $L_\lambda$ gives $G_\lambda A_\lambda=I$. From \eqref{eq:res}, the kernels of $G_\lambda$ coincide. Denote their common closed kernel by $F$. The operator $A_\lambda G_\lambda$ is a projection with range $\ran A_\lambda$ and kernel $F$, so
\[
 X=\ran A_\lambda\dotplus F\qquad(\lambda\in C_s).
\]
By \eqref{eq:range}, for every $\zeta$ with $e^\zeta\in C_s$ the map $\operatorname{ev}_\zeta|_F:F\to E$ is a bounded bijection. Indeed evaluation at $\zeta$ is onto, has kernel $\ran A_{e^\zeta}$, and agrees with a translate of the chosen evaluation up to an invertible power of $m$. Its restriction has bounded inverse by the bounded inverse theorem.

The path argument requires norm continuity of evaluation. It makes no continuity assumption on $G_\lambda$. Write $a=\log s$ and $B_t=\operatorname{ev}_{a+it}$ for $0\le t\le2\pi$. Choose a radius $\eta>0$ so that the closed discs of radius $\eta$ centered on this segment lie in $\Sigma$. Finitely many translates of $Q$ cover these discs, so $\norm{f(\zeta)}\le C\norm f_X$ there with $C$ independent of $f$. Cauchy's derivative estimate and integration on the segment give
\[
 \norm{B_t-B_{t'}}\le (C/\eta)\abs{t-t'}.
\]
We obtain the norm-continuous path
\[
 \gamma(t)=\bigl(\operatorname{ev}_{a+it}|_F\bigr)
             \bigl(\operatorname{ev}_{a}|_F\bigr)^{-1}\qquad(0\le t\le2\pi)
\]
in $GL(E)$. Equivariance gives $\gamma(0)=I_E$ and $\gamma(2\pi)=m$. This contradicts the Fredholm index invariant of \eqref{eq:m}. If a generalized resolvent were defined on a neighborhood of $C_s$, the connected circle would lie in a single component of the neighborhood, and restriction to the circle would give precisely the excluded family. This proves Theorem~\ref{thm:negative}. The obstruction concerns all closed linear complements in $X$, without imposing any module or subalgebra restriction.

\Needspace{16\baselineskip}
\section{Fixing both complements near a compact set}\label{sec:positive}
Return to the two choices in Section~\ref{sec:question}. A complement $M$ of $\ran A_\lambda$ must supply one representative of each quotient class. A complement $N$ of $\ker A_\lambda$ must be the space left after removing the kernel component of a solution. We shall fix $M$ by finding representatives and $N$ by finding a map that gives coordinates on every kernel. Both tasks begin with a choice that varies holomorphically.

\subsection{Analytic input and polynomial approximation}\label{sub:input}
Take $U,K,\lambda_0$ as in Theorem~\ref{thm:positive}. By M\"uller's Theorem~13.10 \cite[pp.~133--134]{Muller} there is a norm-holomorphic family $R_\lambda$ on $\rho_{\mathrm{Sap}}(T)$ satisfying $A_\lambda R_\lambda A_\lambda=A_\lambda$ and $R_\lambda A_\lambda R_\lambda=R_\lambda$. Restrict this family to $U$. The construction below needs only the equation $A_\lambda R_\lambda A_\lambda=A_\lambda$. It gives holomorphic idempotents
\[
 p_\lambda=I-A_\lambda R_\lambda,\qquad n_\lambda=I-R_\lambda A_\lambda,
\]
with
\begin{equation}\label{eq:defects}
 p_\lambda A_\lambda=0,\quad\ker p_\lambda=\ran A_\lambda,
 \qquad A_\lambda n_\lambda=0,\quad\ran n_\lambda=\ker A_\lambda.
\end{equation}
For example $p_\lambda x=0$ gives $x=A_\lambda R_\lambda x$. The range identity for $n_\lambda$ follows by applying it to a vector in the kernel of $A_\lambda$. Idempotence follows by expanding the squares and using the inner inverse identity.
\par
Why use polynomials in $\lambda$? Modulo $\ran A_\lambda$ we have $Tx\equiv\lambda x$ for every $x\in X$. On $\ker A_\lambda$ we have $Tx=\lambda x$ outright. Iterating either relation lets us replace scalar powers by powers of $T$. In the first case we may apply $T$ after choosing a representative. In the second we must use the relation while the vector still lies in the kernel.
\par\Needspace{7\baselineskip}
\phantomsection\label{sym:regions}We need a connected neighborhood of $K\cup\{\lambda_0\}$ with room for an enclosing contour. For $U\ne\C$, the preimage of this compact set under a Riemann map $\D\to U$ lies in $|z|<t_1$ for some $0<t_1<1$. Choose $t_1<t_2<1$ and take the images $E_j$ of the closed discs of radii $t_j$. The map is injective on a neighborhood of both discs, so their images are compact Jordan regions with $E_1\subset\operatorname{int}E_2$. For $U=\C$ use concentric closed discs with $K\cup\{\lambda_0\}$ in the smaller interior. Set $V=\operatorname{int}E_1$.

Take as contour the image of $|z|=t$ with $t_1<t<t_2$, or an intermediate circle if $U=\C$. For a holomorphic $\B(X)$-valued function on $U$, Cauchy's formula and Riemann sums give uniform approximation on $E_1$ by finite sums of operator coefficients times scalar reciprocals with poles off $E_1$. The approximation is uniform because the contour is separated from $E_1$ and the integrand is jointly continuous there. Scalar Runge approximation on $E_1$, whose complement is connected, approximates each reciprocal by polynomials. The resulting operator-valued polynomials are in $\lambda$, as the pencil requires.

\subsection{Holomorphic transport}\label{sub:transport}
The spaces $p_\lambda X$ represent the quotients and $n_\lambda X$ are the kernels. To approximate maps between fixed spaces, first identify each of these spaces with its value at $\lambda_0$. We use Kato's transport argument \cite[Ch.~II, \S4.2, pp.~99--102]{Kato}. If $p=u p(\lambda_0)u^{-1}$ and $u'=Hu$, then $Hp-pH=p'$. Which $H$ will do? Differentiating $p^2=p$ gives $p'p+pp'=p'$ and $pp'p=0$. Multiplication of the commutator equation on the right and on the left by $p$ gives
\[
 (I-p)Hp=p'p,\qquad pH(I-p)=-pp'.
\]
The diagonal blocks commute with $p$. Taking both zero gives $H=p'p-pp'$ and indeed $Hp-pH=p'$. It remains to solve $u'=Hu$, $u(\lambda_0)=I$, with $u$ invertible on $U$.

Define $U_0=I$ and $U_{j+1}(\lambda)=\int_{\lambda_0}^{\lambda}H(\xi)U_j(\xi)\,d\xi$. Each integral is path independent by the Cauchy theorem in the simply connected domain (apply continuous linear functionals to the Banach-valued integral). On a path of length $l$ with $\norm H\le M$, induction by integration along its prefixes bounds $\norm{U_j(\lambda)}\le(Ml)^j/j!$. On a compact subset of $U$, finitely many fixed paths followed by short segments in discs with closures in $U$ supply uniform bounds on $l$ and $M$. Therefore $u=\sum_{j\ge0}U_j$ converges locally uniformly and solves the differential equation. The same iteration, with right multiplication and a minus sign, solves $y'=-yH$, $y(\lambda_0)=I$. Then $(yu)'=0$ gives $yu=I$. Near $\lambda_0$ the Neumann series inverts $u$, so $uy=I$ there and hence throughout $U$ by the identity theorem. Thus $y=u^{-1}$. Differentiation shows that $u^{-1}pu$ is constant since $p'+pH-Hp=0$.

Apply this argument to each of the two idempotents in \eqref{eq:defects}. There are normalized holomorphic invertible families $u_\lambda,v_\lambda$ such that, with $e=p_{\lambda_0}$ and $f=n_{\lambda_0}$,
\begin{equation}\label{eq:transport}
 p_\lambda=u_\lambda e u_\lambda^{-1},\qquad
 n_\lambda=v_\lambda f v_\lambda^{-1},\qquad u_{\lambda_0}=v_{\lambda_0}=I.
\end{equation}
These identities supply coordinates. The spaces $u_\lambda eX$ and $v_\lambda fX$ can still move.

\emph{One calculation for both complements.} Let $S:Y\to X$ and $L:X\to Y$ be bounded linear maps between Banach spaces. Which vector $Sy$ has the same $L$-coordinate as $x$? If $LS$ is invertible on $Y$, solving $(LS)y=Lx$ gives
\[
 x\longmapsto S(LS)^{-1}Lx.
\]
It fixes every $Sy$ and kills $\ker L$. Since $L(x-Sy)=0$ for the chosen $y$, this is the projection onto $\ran S$ along $\ker L$. Hence
\[
 X=\ran S\dotplus\ker L.
\]
When $\ker L=\ran A_\lambda$ we want $\ran S=M$ fixed, so we shall fix $S$. When $\ran S=\ker A_\lambda$ we want $\ker L=N$ fixed, so we shall fix $L$. In each case we start with $LS=I_Y$ and can tolerate an error of norm less than one in this product.
\Needspace{12\baselineskip}
\subsection{A fixed complement of the ranges}\label{sub:ranges}
Put $D=T-\lambda_0 I$ and $\delta=\lambda-\lambda_0$, so $D=A_\lambda+\delta I$. If $e=0$, then $p_\lambda=0$ throughout $U$ and we take $W=Q_\lambda=0$. Suppose $e\ne0$. Use $Y=eX$ and $L=e u_\lambda^{-1}=u_\lambda^{-1}p_\lambda$, whose kernel is $\ran A_\lambda$. The choice $Sz=u_\lambda z$ gives $LS=I_{eX}$. Can we replace it by $Sz=Wz$ independent of $\lambda$ while keeping $LS$ close to $I_{eX}$?

First try a polynomial $I+\delta c$ with $c\in\B(X)$. Replacing $\delta c$ by $Dc$ changes its values only by vectors in the range, since
\[
 (e+Dce)-(I+\delta c)e=A_\lambda ce.
\]
Thus $L$ sees exactly the same values. More generally $LD=\delta L$ and iteration gives
\begin{equation}\label{eq:leftlift}
 e u_\lambda^{-1}D^j=(\lambda-\lambda_0)^j e u_\lambda^{-1}\qquad(j\ge0).
\end{equation}
For a polynomial \phantomsection\label{sym:rangeW}$P(\lambda)=\sum_{j=0}^d(\lambda-\lambda_0)^j c_j$ approximating $u_\lambda$ on $E_1$, \eqref{eq:leftlift} therefore gives
\[
 W=\sum_{j=0}^d D^j c_j e,\qquad h_\lambda=e u_\lambda^{-1}W=e u_\lambda^{-1}P(\lambda)e.
\]
The factor $e$ on the right gives $We=W$, so $WX=W(eX)$. For $S=W|_{eX}$ the product $LS$ acts on $eX$ as $h_\lambda$. The error is
\[
h_\lambda-e=e u_\lambda^{-1}(P(\lambda)-u_\lambda)e.
\]
Thus boundedness of $e u_\lambda^{-1}$ on $E_1$ lets us choose $P$ with $\norm{h_\lambda-e}<1/2$ throughout $E_1$.

The operator \phantomsection\label{sym:corner}$h_\lambda$ belongs to $e\B(X)e$, the closed subalgebra with identity $e$ obtained as the range of the projection $B\mapsto eBe$. Its Neumann inverse $k_\lambda=e+\sum_{j\ge1}(e-h_\lambda)^j$ is holomorphic on $V$ and satisfies $h_\lambda k_\lambda=k_\lambda h_\lambda=e$. The projection $S(LS)^{-1}L$ of Section~\ref{sub:transport} is therefore
\[
 Q_\lambda=Wk_\lambda e u_\lambda^{-1}.
\]
Indeed, $Q_\lambda W=Wk_\lambda h_\lambda=W$ and $LQ_\lambda=h_\lambda k_\lambda L=L$. Thus $Q_\lambda$ fixes $WX$ and maps into $WX$, with $\ker Q_\lambda=\ker L=\ran A_\lambda$. In particular $Q_\lambda A_\lambda=0$ and $p_\lambda Q_\lambda=p_\lambda$, since $p_\lambda=u_\lambda L$. These conclusions also hold when $e=0$.

\Needspace{18\baselineskip}
\subsection{A fixed complement of the kernels}\label{sub:kernels}
If $f=0$, then every $A_\lambda$ on $U$ is injective by \eqref{eq:defects} and \eqref{eq:transport}. Take $W_*=Q_{*,\lambda}=0$. Otherwise use $Y=fX$ and $Sz=v_\lambda z$, so $\ran S=\ker A_\lambda$. This time we have to fix $L$ because its kernel is to complement all these spaces. The moving choice $L=fv_\lambda^{-1}$ gives $LS=I_{fX}$. We therefore approximate the \emph{inverse} transport and seek a fixed map $W_*:X\to fX$. The star in $W_*$ is a label for this second construction.

Which order preserves the values on $\ker A_\lambda$? For the polynomial $I+\delta b$ with $b\in\B(X)$ we have
\[
 (f+fbD)-f(I+\delta b)=fb A_\lambda.
\]
The difference vanishes on the kernel because $A_\lambda$ now acts first. In general $A_\lambda v_\lambda f=0$ by \eqref{eq:defects} and \eqref{eq:transport}, so $Dv_\lambda f=\delta v_\lambda f$. Iterating gives
\begin{equation}\label{eq:rightlift}
 D^j v_\lambda f=(\lambda-\lambda_0)^j v_\lambda f\qquad(j\ge0).
\end{equation}
Thus for \phantomsection\label{sym:kernelW}$P_*(\lambda)=\sum_{j=0}^{d_*}(\lambda-\lambda_0)^j d_j$ approximating $v_\lambda^{-1}$ we place the powers of $D$ on the right. By \eqref{eq:rightlift},
\[
 W_* =\sum_{j=0}^{d_*} f d_j D^j,\qquad
 h_{*,\lambda}=W_*v_\lambda f=fP_*(\lambda)v_\lambda f.
\]
Here $fW_*=W_*$. With $L=W_*$ and $Sz=v_\lambda z$ on $fX$, the product $LS$ acts as $h_{*,\lambda}$ on $fX$. Its error is
\[
 h_{*,\lambda}-f=f(P_*(\lambda)-v_\lambda^{-1})v_\lambda f.
\]
Thus boundedness of $v_\lambda f$ lets us ensure $\norm{h_{*,\lambda}-f}<1/2$ on $E_1$. The same Neumann series gives a holomorphic inverse \phantomsection\label{sym:othercorner}$k_{*,\lambda}$ in $f\B(X)f$ on $V$. To find the kernel vector $v_\lambda fz$ with coordinate $W_*x$, solve $h_{*,\lambda}z=W_*x$ in $fX$. The projection onto the kernel is
\[
 Q_{*,\lambda}=v_\lambda f k_{*,\lambda}W_*.
\]
Indeed, $Q_{*,\lambda}v_\lambda f=v_\lambda f k_{*,\lambda}h_{*,\lambda}=v_\lambda f$ and $W_*Q_{*,\lambda}=h_{*,\lambda}k_{*,\lambda}W_*=W_*$. Thus $Q_{*,\lambda}$ projects onto $v_\lambda fX=\ker A_\lambda$ along $\ker W_*$. Consequently $A_\lambda Q_{*,\lambda}=0$ and $Q_{*,\lambda}n_\lambda=n_\lambda$. This includes the case $f=0$. Both approximations work on the same $E_1$, with independent accuracy requirements.

Why did we need no interpolation at $\lambda_0$? We used only the invertibility of the two coordinate products. If idempotent maps are wanted, replace each approximant $P$ by $P+I-P(\lambda_0)$ before substitution, at most doubling the error. For the nonzero defects, $eD=Df=0$ then gives $eW=e$ and $W_*f=f$. Together with $We=W$ and $fW_*=W_*$ these imply $W^2=W$ and $W_*^2=W_*$. The zero maps already have this property.

\subsection{The compatible generalized inverse}\label{sub:inverse}
Set $M=WX$ and $N=\ker W_*$. We can now use the two choices from Section~\ref{sec:question} for every $A_\lambda$ on $V$. Given $y$, first discard $Q_\lambda y\in M$. The remainder lies in $\ran A_\lambda$, so $R_\lambda$ gives a preimage. Subtract its component in $\ker A_\lambda$ using $Q_{*,\lambda}$. This leaves the unique preimage in $N$ of the retained datum. Thus
\begin{equation}\label{eq:G}
 G_\lambda=(I-Q_{*,\lambda})R_\lambda(I-Q_\lambda).
\end{equation}
All factors are norm-holomorphic on $V$. The identities just proved yield
\begin{align*}
 A_\lambda G_\lambda&=(I-p_\lambda)(I-Q_\lambda)=I-Q_\lambda,\\
 G_\lambda A_\lambda&=(I-Q_{*,\lambda})(I-n_\lambda)=I-Q_{*,\lambda}.
\end{align*}
It follows that $A_\lambda G_\lambda A_\lambda=A_\lambda$ since $Q_\lambda A_\lambda=0$, and $G_\lambda A_\lambda G_\lambda=G_\lambda$ since $Q_{*,\lambda}G_\lambda=0$. We have $\ker G_\lambda=M$. One inclusion follows from the rightmost factor in \eqref{eq:G}, and if $G_\lambda x=0$ the first product equation gives $x=Q_\lambda x$. We also have $\ran G_\lambda=N$. Inclusion follows from the leftmost factor, and $G_\lambda A_\lambda=I-Q_{*,\lambda}$ is onto $N$. These identities establish both asserted topological direct sums.

Finally, for arbitrary $\lambda,\mu\in V$ the common kernel and range give $G_\lambda Q_\mu=0$ and $Q_{*,\lambda}G_\mu=0$. Hence
\[
 G_\lambda A_\mu G_\mu=G_\lambda,\qquad
 G_\lambda A_\lambda G_\mu=G_\mu.
\]
Subtract and use $A_\mu-A_\lambda=(\lambda-\mu)I$ to obtain \eqref{eq:res}. This proves Theorem~\ref{thm:positive}.

\Needspace{13\baselineskip}
\section{Scope of the answer}\label{sec:scope}
Where would the positive construction fail on the annulus of Theorem~\ref{thm:negative}? M\"uller's Theorem~13.10 still supplies $R_\lambda$ and hence $p_\lambda$. Suppose we could transport $p_\lambda$ as in \eqref{eq:transport} around $C_s$ by a single-valued family continuous in operator norm, with $\lambda_0=s$ and $e=p_s$. Then $u_{\lambda(t)}$ would carry $eX$ onto $p_{\lambda(t)}X$, a complement of $\ker B_t=\ran A_{\lambda(t)}$, where $\lambda(t)=se^{it}$ and $B_t$ is evaluation as in Section~\ref{sub:path}. Hence
\[
 H_t=B_t u_{\lambda(t)}|_{eX}:eX\longrightarrow E
\]
would be a continuous family of isomorphisms. Since $u_{\lambda(2\pi)}=u_{\lambda(0)}$ and $B_{2\pi}=mB_0$, the path $H_tH_0^{-1}$ would join $I_E$ to $m$. The index obstruction therefore arises before polynomial approximation. Section~\ref{sub:path} rules out a common complement directly and answers C.13.2 negatively.

What distinguishes the two substitutions in Theorem~\ref{thm:positive}? For any $B\in\B(X)$, a correction $A_\lambda B$ is invisible in the quotient by $\ran A_\lambda$, whereas a correction $BA_\lambda$ vanishes on $\ker A_\lambda$. These two elementary tests explain the orders of multiplication in \eqref{eq:leftlift} and \eqref{eq:rightlift}. Simple connectivity supplies the transport and approximation used to make both choices uniform near $K$. The complements may depend on $K$. We assert no necessity of simple connectivity for an individual operator.

\Needspace{30\baselineskip}
\section*{Notation used in the construction}\label{notation}
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\newcommand{\noteref}[2]{\hyperref[#2]{\S\ref*{#1}, p.~\pageref*{#2}}}
\newcommand{\notegroup}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.25\linewidth}p{.50\linewidth}r@{}}
\hline
\textsc{Symbol} & \textsc{Meaning} & \textsc{Location}\\
\hline
\notegroup{Pencil and spectral sets}
$A_\lambda,\ \rho_{\rm Sap}(T)$ & $T-\lambda I$ and the Saphar resolvent set & \noteref{sec:question}{sec:question}\\
$\rho_\ell(T)$ & Left-invertibility set & \noteref{sec:question}{thm:negative}\\
$G_\lambda$ & Generalized resolvent & \noteref{sec:question}{eq:res}\\
\notegroup{The annular counterexample}
$E,\ m$ & $\ell^p\oplus_\infty\ell^q$ and its twist operator \eqref{eq:m} & \noteref{sub:twist}{eq:m}\\
$\Sigma,Q$ & Logarithmic strip and its fundamental region & \noteref{sub:sections}{sym:strip}\\
$X,T$ & Twisted section space and multiplication by $e^\zeta$ & \noteref{sub:sections}{sym:strip}\\
$\Phi$ & Gaussian sum \eqref{eq:gaussian} & \noteref{sub:sections}{eq:gaussian}\\
$J_\lambda,\ \operatorname{ev}_\zeta$ & Interpolation map and point evaluation & \noteref{sub:sections}{sym:interpolation}\\
$L_\lambda$ & Left inverse by bounded division \eqref{eq:leftinverse} & \noteref{sub:division}{eq:leftinverse}\\
$C_s,F,B_t,\gamma$ & Circle, common kernel under the hypothesis, evaluation and path in $GL(E)$ & \noteref{sub:path}{sub:path}\\
\notegroup{The simply connected construction}
$U,K,V,\lambda_0$ & Domain, compact set, smaller neighborhood and base point & \noteref{sec:question}{thm:positive}\\
$R_\lambda,p_\lambda,n_\lambda$ & Analytic generalized inverse and defect projections & \noteref{sub:input}{sub:input}\\
$E_1,E_2$ & Nested compact Jordan regions & \noteref{sub:input}{sym:regions}\\
$u_\lambda,v_\lambda,e,f$ & Two normalized transports and initial defects & \noteref{sub:transport}{eq:transport}\\
$D,P,W$ & Shifted pencil base, approximant, fixed map of representatives & \noteref{sub:ranges}{sym:rangeW}\\
$h_\lambda,k_\lambda,Q_\lambda$ & Corner element, its inverse and projection onto $WX$ & \noteref{sub:ranges}{sym:corner}\\
$P_*,W_*,h_{*,\lambda}$ & Approximant to $v_\lambda^{-1}$, fixed coordinate map and corner element & \noteref{sub:kernels}{sym:kernelW}\\
$k_{*,\lambda},Q_{*,\lambda}$ & Other corner inverse and projection onto $\ker A_\lambda$ & \noteref{sub:kernels}{sym:othercorner}\\
$M,N$ & Fixed complements $WX$ and $\ker W_*$ & \noteref{sub:inverse}{sub:inverse}\\
\hline
\end{tabular*}
\endgroup

\Needspace{9\baselineskip}
\subsection*{AI declaration}
In Section 1 (origins of the investigation and related work), I trace how the earlier work shaped my approach and describe when AI entered the investigation and what it contributed. This investigation grew out of several years of work on related problems in operator theory. I first encountered some of those questions in remarks and problem lists, and studying them helped me see what a successful argument for the present problem would have to accomplish.

\end{document}